\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,amsmath,amsthm,geometry,microtype,hyperref}
\hypersetup{colorlinks=true,linkcolor=black,urlcolor=black,citecolor=black,pdfauthor={Tuomas Peronvuo},pdftitle={The information cost of permuting continued-fraction digits}}
\newtheorem{thm}{Theorem}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{remark}
\newtheorem*{rem}{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\cX}{\mathcal X}

\newcommand{\PGL}{\mathrm{PGL}}

\newcommand{\SL}{\mathrm{SL}}

\newcommand{\one}{\mathbf 1}

\newcommand{\la}{\lambda}

\author{Tuomas Peronvuo}
\date{1 January 2027}
\title{The information cost of permuting continued-fraction digits\\[4pt]\large An exact rate from a two-block entropy maximization}
\begin{document}
\maketitle
\begin{abstract}
Given two strings of indicators of digit one in the continued fractions of $x$ and $Ax$, how many bits must a permutation carry to force a specified agreement? For rational fractional-linear $A$ we give a computable limiting rate for every input of effective Hausdorff dimension one. It depends only on the primitive absolute determinant of $A$. We also obtain exponentially small exceptions for lists below the rate and exponentially good coverage above it. The finite optimization uses two copies of a block, even though a permutation can join arbitrarily many blocks. The proof combines a tensor inequality, a lattice cross section and a conditional information estimate. A two-digit coupling gives a strict improvement over the single-digit information bound throughout the interior above chance.
\end{abstract}

\section{The operational question}

For an irrational $y$ put $U_i(y)=\one_{\{a_i(y)=1\}}$, with $a_1,a_2,\ldots$ its regular continued-fraction digits after the integer part. Write $K(w\mid n)$ for prefix-free program length given $n$ on a fixed universal machine. For $0<a<1$ and $A\in\PGL_2(\Q)$ set
\[
 L_N(x,A,a)=\min_\pi\left\{K(\pi\mid N):
     \sum_{i=1}^N\one_{\{U_i(x)=U_{\pi(i)}(Ax)\}}\ge aN\right\},
\]
over permutations of $[N]=\{1,\ldots,N\}$, with empty minimum $+\infty$. Let $m$ be the absolute determinant of the primitive integral representative of $A$. Information is in bits. We use $\ln$ for natural logarithms and $\log$ for base two.

\begin{thm}\label{main}
There is a convex nondecreasing function $R_m:(0,1)\to[0,1]$, computable on the open interval uniformly in $m$, with the following properties.
\begin{enumerate}
\item For every $x$ whose binary fractional prefixes satisfy $K(x_1^n\mid n)=n-o(n)$,
\[
                    L_N(x,A,a)/N\longrightarrow R_m(a)
\]
for every $a$ in the interval. This includes Lebesgue-almost every $x$.
\item Fix $a$ and $\delta>0$. Every prescribed list of at most $2^{N(R_m(a)-\delta)}$ permutations succeeds on a set of Lebesgue measure at most $e^{-cN}$ in $[0,1]$. Some lists of at most $2^{N(R_m(a)+\delta)}$ succeed outside sets of measure at most $e^{-cN}$. Here $c>0$ may depend on $A,a,\delta$, and $N$ is sufficiently large.
\item Formula \eqref{interval} gives convergent, finite, two-sided bounds. If $p=\log(4/3)$ and $a_0=p^2+(1-p)^2$, then $R_m(a)=0$ for $a\le a_0$. For $a_0<a<1$ and $m>1$ the rate is positive and strictly below the mutual information of two Bernoulli-$p$ variables with agreement $a$. Also $R_1\equiv0$.
\end{enumerate}
\end{thm}

The optimal coefficient for $A x=2x$ was left open in \cite{short,large}. The algorithm below prioritizes provable convergence over speed. The number of variables grows very rapidly. No numerical evaluation of the limiting rate is assumed. The rate formula is independent of the positivity argument. Section~\ref{positive} gives the latter in full, adapting the two-count argument of \cite{short}. For background on individual rate distortion and geodesic cross sections see \cite{VV,AS}.

\section{A finite permutation problem}

Fix $k\ge1$. Write $x=(U,V)\in\cX=\{0,1\}^k\times\{0,1\}^k$ and $\iota x=(V,U)$. A string of $b$ such blocks specifies two strings of $bk$ bits. Let $A_\pi$ count agreements under a matching from the first to the second string. A partial bijection $S:I\to J$ between subsets of $[k]$ defines a matching on a pair of blocks $x,y$. Use $S$ within $x$ and $S^{-1}$ within $y$. For $i\notin I$ join $U_i(x)$ to $V_i(y)$ and for $j\notin J$ join $U_j(y)$ to $V_j(x)$. Write $A_S(x,y)$ for the number of agreements on these $2k$ edges.

For an exchangeable law $P$ on $\cX$, meaning $\iota_*P=P$, put
\begin{equation}\label{program}
 B_k(P,a)=\frac12\max\sum_S\la_S H(Q_S),\qquad
 R_k(P,a)=\frac{H(P)-B_k(P,a)}{k}.
\end{equation}
The maximum is over a probability vector $\la$ and pair laws $Q_S$ on $\cX^2$ satisfying
\[
 \sum_S\la_S(Q_{S,1}+Q_{S,2})/2=P,\qquad
 \sum_S\la_S\E_{Q_S}A_S\ge 2ka.
\]
Treat $\la_S Q_S$ as a single joint law. The objective uses entropy conditional on $S$ and is continuous and concave. The choice $S=\varnothing$, $x\sim P$, $y=\iota x$ achieves perfect score. By this choice and entropy subadditivity,
\[
             0\le R_k(P,a)\le H(P)/(2k)\le1 .
\]
The function is convex and nondecreasing in $a$, by mixing joint laws. Extend by zero for $a<0$.

\begin{lemma}[Two-block inequality]\label{tensor}
For $g:\cX\to\R$ symmetric under $\iota$ and $s\ge0$, let
\[
 Z_S(g,s)=\sum_{x,y}2^{g(x)+g(y)+s A_S(x,y)}.
\]
For every $b$ and every matching,
\begin{equation}\label{part}
 \sum_{x_1,\ldots,x_b}2^{\sum_i g(x_i)+s A_\pi}
       \le \left(\max_S Z_S(g,s)\right)^{b/2}.
\end{equation}
Equality is achievable for even $b$. Moreover
\begin{equation}\label{dual}
 B_k(P,a)=\inf_{s\ge0,\;g\circ\iota=g}
       \left\{\tfrac12\max_S\log Z_S(g,s)-\E_Pg-ska\right\}.
\end{equation}
\end{lemma}
\begin{proof}
The edge kernel $2^{s\one_{\{u=v\}}}$ is the inner product of the vectors
\[
        f(u)=(1,\sqrt{2^s-1}\,\one_{\{u=0\}},
                     \sqrt{2^s-1}\,\one_{\{u=1\}}).
\]
At a block with internal partial bijection $S$, sum over its label $x$ the weight $2^{g(x)}$ times all internal kernels and the tensor product of $f$ for every unpaired bit. This gives a tensor $T_S$. The remaining edges contract distinct vertices. Each summation index occurs in exactly two tensors. Cauchy--Schwarz in that index replaces those two tensors by their pointwise Euclidean norms in the index, preserving their full Frobenius norms. Iterating bounds the contraction by the product of those norms. In the square of one norm, swap the two strings in the second copy. This turns the internal matching into $S^{-1}$ and gives exactly the cross edges above. Symmetry of $g$ gives $\|T_S\|_2^2=Z_S(g,s)$. Repeating a maximizing pair proves equality for even $b$.

For the dual, the Gibbs formula for $\log Z$ gives the upper bound. For equality consider all triples consisting of the mean endpoint law, a score at most the mean score per position, and a value at most half the conditional entropy. This set is closed and convex by compactness, concavity and downward closure. Strictly separate $(P,a,B_k(P,a)+\eta)$ from it for $\eta>0$. The coefficient of the value must be positive, since $(P,a,B_k(P,a))$ is feasible. Normalize it to one. The score coefficient is nonnegative by downward closure and may be written $sk$. Maximizing the resulting functional over the pair laws gives $\frac12\max_S\log Z_S$ by Gibbs' formula. Finally the transform $(x,y)\mapsto(\iota y,\iota x)$ leaves $A_S$ unchanged. Convexity of log partition permits replacing $g$ by $(g+g\circ\iota)/2$. Let $\eta$ decrease to zero.
\end{proof}

\begin{lemma}[Volume and covering]\label{cover}
For block types $P_b\to P$, with $P$ exchangeable, the largest number of words of type $P_b$ matched with score at least $abk$ by one permutation has logarithm $b B_k(P,a)+o(b)$ for $0<a<1$. The type can be covered by $2^{bkR_k(P,a)+o(b)}$ permutations. Thresholds converging to $a$ are allowed.
\end{lemma}
\begin{proof}
The upper volume bound follows from \eqref{part} on the specified type and then \eqref{dual}, first fixing $g,s$. For the reverse, mix a maximizing law with a small fixed fraction $\rho$ of the perfect-score construction. This gives strict slack and costs at most $\rho H(P)$ per block in the objective. Approximate this joint law by counts on $\lfloor b/2\rfloor$ pairs, prescribing which pairs have each $S$. Use a single arbitrary extra block if necessary. Multinomial counting within the groups of equal $S$ gives at least $2^{b(B_k-\rho H(P)-o(1))}$ words. All have a common type tending to $P$. Editing $o(b)$ blocks produces the target type and loses at most $2k$ agreements per edit. Each image has at most $2^{o(b)}$ preimages by a Hamming ball bound on the fixed alphabet. Send $\rho\downarrow0$.

Simultaneously permuting the block indices acts transitively on the type class and conjugates the matching. If its size is $M$ and a largest ball has size $V$, independent uniform conjugates cover the class with positive probability using at most $\lceil (M/V)(1+\ln M)\rceil$ permutations. The class size is $2^{bH(P_b)+o(b)}$. A minimum cover is found by finite exhaustive search from the counts and the integer threshold whenever a cover exists.
\end{proof}

\begin{rem}
For a computable symmetric $P$ and computable interior $a$, \eqref{program} is computable. The dual gives decreasing upper bounds on $B_k$ by rational trials. For lower bounds enumerate rational joint candidates, with endpoint law $P'$ and score strictly above $a+2\|P'-P\|_{\rm TV}$. Apply a maximal coupling from $P'$ to $P$ at each endpoint, keeping $S$ fixed. The expected fraction of changed endpoints is the indicated total variation, so the score loss is at most twice that value. If $d=\|P'-P\|_{\rm TV}$ is small, the conditional entropy loss per block is at most $H_{\rm bin}(2d)+2d\log|\cX|^2$ by conditioning on any change and using the size of the pair alphabet. One may use rational upper bounds on $d$ below $1/4$. Strict slack via the perfect-score law guarantees convergence, including on faces with zero probabilities.
\end{rem}

\section{A symmetric block source from two lattices}

We give details of the section used in \cite{short} to specify exactly which data can be recovered at the two ends of a block. For now take $Ax=mx$, $m\ge2$. Use $G=\SL_2(\R)$, $\Gamma=\SL_2(\Z)$ and
\[
 a_t=\mathrm{diag}(e^{-t/2},e^{t/2}),\quad
 u(t)=\begin{pmatrix}1&0\\t&1\end{pmatrix},\quad
 D=\mathrm{diag}(\sqrt m,1/\sqrt m).
\]
The space $X=G/(\Gamma\cap D\Gamma D^{-1})$ has finite invariant probability $M$ by finite index, since the subgroup contains a principal congruence subgroup. Points are pairs $(g\Gamma,gD\Gamma)$ of column lattices. Both marginals are Haar. With $W=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ we have $DWD=W$. Hence $g\mapsto gDW$ realizes the exchange of coordinates on $X$ and preserves $M$. The relation $u(x)D=D u(mx)$ explains the fixed scale factor in the second record stream.

\subsection{Records and time}

In a lattice with no axial vector call $(q,p)$ a record if $q>0$ and $|p|$ is smaller than for every vector of smaller positive horizontal coordinate. Almost every lattice satisfies the assumption. The projections are dense and injective. For each upper bound on $q$ the minimum exists by discreteness. The records extend infinitely in both directions. Consecutive records have opposite vertical signs by testing their difference. They form a basis, since otherwise a nonzero lattice vector in the centered parallelogram would have horizontal magnitude below the larger horizontal coordinate and vertical magnitude below the larger vertical magnitude, contradicting consecutiveness.

The last two records at horizontal threshold one are the ordered columns of
\begin{equation}\label{chart}
 C=\begin{pmatrix}
 h\beta & h\\
 -\epsilon/[h(1+\alpha\beta)]&\epsilon\alpha/[h(1+\alpha\beta)]
 \end{pmatrix},\qquad 0<\alpha,\beta<1,\quad \epsilon=\pm1 .
\end{equation}
Conversely a basis with these ratios gives consecutive records. In a combination with horizontal coordinate strictly between zero and $h$, coefficients of opposite signs add the vertical magnitudes, and nonnegative coefficients can use only the first column. The next record is the first column plus $j=\lfloor1/\alpha\rfloor$ copies of the second, since the new pair again satisfies these conditions. Thus $1/(j+\beta)<h\le1$. With age $v=-2\ln h$, the flow $a_t$ increases age at speed one until the next crossing at roof $2\ln(j+\beta)$. At this crossing the parameters become
\[
       (\alpha,\beta,\epsilon)\mapsto
          (\{1/\alpha\},1/(j+\beta),-\epsilon).
\]
Label this crossing by $\one_{\{j=1\}}$, the digit just completed. This convention is important. The vertical ratio gives the entire sequence of future digits, and the horizontal row alone determines all past labels and crossing times by the backwards Euclidean algorithm.

The Haar element in these coordinates is proportional to
\[
          \frac{d\alpha\,d\beta\,dv}{(1+\alpha\beta)^2},
         \qquad 0\le v<2\ln(j+\beta),
\]
with equal sign weights, by substituting in $dq_-\,dq\,dp/|q|$ on a determinant sheet. The section probability is the natural extension of Gauss measure. Its mean roof equals
$2\int_0^1(-\ln t)\,dt/((1+t)\ln2)=\pi^2/(6\ln2)$
by invariance of the backward parameter under return. Write $\lambda=6\ln2/\pi^2$ for the intensity. Also the Haar marginal satisfies
\begin{equation}\label{tail}
 \Pr(h<z)\le (24/\pi^2)z,\qquad 0<z\le1.
\end{equation}
Indeed, for fixed age $v$ the roof condition implies $\alpha<2e^{-v/2}$, and the normalized density after summing signs is at most $6/\pi^2$.

For each $k$ choose computably a positive integer $\ell$ with $|\lambda\ell\ln2-k|<1$, and put $T=\ell\ln2$. In $(0,T]$ let $L_i$ count the crossings in coordinate $i$ and let $Y$ be the pair of label strings, each cut to its first $k$ entries or padded with zeros at the end. Write
\[
 P_k=\mathcal L_M(Y),\quad
 \eta_k=k^{-1}\E_M\big(|L_1-k|+|L_2-k|\big),\quad
 b_k=2\log(\ell+4)/k .
\]
Then $P_k$ is symmetric. Each count is at most $\ell+2$ since records at least double horizontally every two crossings. Ergodicity gives $L_i/T\to\lambda$ almost surely, hence $\eta_k\to0$ by bounded convergence. For instance apply the ergodic theorem to unit-time counts, using the density above for their mean. The time-one and all nonzero time maps are ergodic: an invariant $L^2$ vector is fixed by both shear groups by contraction under conjugation in the respective time directions and strong continuity. These groups generate $G$.

The laws of $(Y,L_1,L_2)$ are computable for fixed $m,k$. Draw the first basis from the above chart and choose uniformly a sheet of the finite cover, found by enumeration modulo $m$. In determinant $-1$ use a fixed integral reflection on the right to orient the first basis. The second basis can be found by enumerating integral basis changes and testing the strict chart inequalities. For both lattices the test of a specified finite itinerary, including the end threshold, has strict inequalities off a null set. Enumerate rational boxes on which these tests certify a given observation and approximate the integrals of the continuous explicit density from below, for example on disjoint dyadic subdivisions. This exhausts every observation up to null sets. The finitely many lower bounds sum to one in the limit, giving upper bounds as well.

\subsection{Actual inputs}

At $u(x)\Gamma$ the horizontal coordinates of records are the distinct convergent denominators of $x$, starting at one. Where several vectors have the same horizontal coordinate, use the smallest absolute vertical coordinate. This follows directly by applying the consecutive-basis argument to successive convergents, whose errors alternate with decreasing magnitudes, and starting at the nearest integer for denominator one. The second stream is the same construction at $mx$ with horizontal coordinates multiplied by $\sqrt m$. The first two denominators may coincide. Label a crossing from the horizontal ratio by testing whether the integer part of the current denominator divided by its predecessor is one, with a default zero when there is no predecessor. After at most a bounded number of initial labels this gives exactly the desired digits, since $q_i/q_{i-1}=a_i+q_{i-2}/q_{i-1}$. These conventions agree with the generic chart at every interior finite itinerary. Thus the finite observations extend to the needed exceptional lattices with continuity at almost every Haar point. At any remaining degeneracies one can define them arbitrarily outside the open regular charts, keeping the count bound. For actual inputs all comparisons at time boundaries reduce to comparing integers or $\sqrt m$ times integers with $2^{j\ell/2}$, including equality.

\section{High-entropy prefix witnesses}

The following step allows individual dimension-one inputs and exponential list bounds without assuming an effective mixing rate. Fix $m,k,\ell,T$ throughout this section, and put $b\to\infty$.

\begin{lemma}\label{witness}
For each $b$ choose at least $2^{b\ell-o(b)}$ distinct binary prefixes of length $b\ell$ and one irrational extension $x$ of each in $[0,1]$. Sample uniformly from these extensions and independently choose $j$ uniformly in $\{0,\ldots,b-1\}$. In $X$ set
\[
 g_j=a_{jT}u(x),\qquad t_j=\{2^{j\ell}x\},\qquad z_j=u(-t_j)g_j .
\]
Then $(z_j,t_j)$ converges in law to $M$ times uniform measure on $[0,1]$, and $g_j$ converges in law to $M$.
\end{lemma}
\begin{proof}
The point $z_j=a_{jT}u(2^{-j\ell}\lfloor 2^{j\ell}x\rfloor)$ is known from the first $j\ell$ bits. The sum of the one-bit conditional entropy deficits given preceding bits is $o(b)$. Consequently for each fixed $d$ the average deficit of the next $d$ bits after $j\ell$, conditional on the prefix, is $o(1)$ by the chain rule, since each bit is counted at most $d$ times and the last $O_d(1)$ blocks cause bounded loss. Pinsker's inequality on these dyadic intervals gives independence and uniformity of $t$ in every joint weak limit with the predictable point. This argument also applies after projecting that point to a compactification.

We justify tightness. For one lattice adjoin a copy of the real projective line at the cusp, recording the shortest line when the shortest length tends to zero. This compactification can be obtained by closing the graph over the one-point compactification of a continuous direction coordinate in a disk: use the unoriented shortest direction on its boundary for shortest length at most $1/3$, taper radially to zero at $1/2$, and set it to zero elsewhere. The line is unique below $1/2$ by the determinant bound, and compactness away from the cusp is Mahler's criterion. Linear maps act continuously at the boundary by their projective actions. Take subsequential limits of the first projections of $z_j,g_j$ there. The latter limit $\omega$ is invariant under $a_T$ by telescoping and is the average under $u(t)$, $0\le t\le1$, of the former. On the boundary only the two coordinate directions can support a finite invariant measure, by recurrence. The lower-shear average gives no mass to the horizontal direction.

Let $F=\max(0,-\ln\lambda_1)$ for shortest length $\lambda_1$. Its increment $F\circ a_T-F$ is bounded and extends to the boundary by $-\ln\|a_T v\|$ for a unit vector $v$ in the indicated direction. Its integral in the limit is nonnegative by telescoping from the uniformly bounded initial heights. The integral on the interior is zero by truncating $F$ and using dominated convergence on the increments. The vertical direction contributes $-T/2$. Thus no boundary mass remains. This proves tightness also for the predictable points, since the shears range over a compact set, and on $X$ by the finite covering.

In a joint limit write $\zeta$ for the law of $z$ and $\mu$ for that of $g$. Then $\mu=\int_0^1 u(t)_*\zeta\,dt$ and $\mu$ is $a_T$ invariant. Translating this integral shows that the total variation change under $u(w)$ is at most $2|w|$. By conjugation and invariance the same bound holds with $w$ replaced by $e^{-nT}w$. Thus $\mu$ is invariant under every lower shear.

For clarity, these two invariances imply $\mu=M$. Smooth $\mu$ on the left by small independent upper shears and diagonal elements with continuous compactly supported densities. Since one may first average by lower shears without changing $\mu$, this measure is absolutely continuous relative to $M$, by the local product chart of $G$. Its forward Ces\`aro averages under $a_T$ converge weakly to $M$ by ergodicity and absolute continuity. Upper shears contract to the identity and the diagonal commutes with the flow. Therefore the same averages converge to the diagonal smoothing of $\mu$, by testing continuous compactly supported functions. Shrinking the diagonal smoothing gives the assertion.

Finally $\zeta$ is invariant under $u(1)$, by differentiating the constant translated unit-interval integrals against continuous compactly supported tests. Haar measure is ergodic under $u(1)$. Here is an elementary justification. A $u(1)$-fixed $L^2$ vector has a periodic orbit under $u(t)$, whose Fourier components are shear eigenvectors. Nonzero frequencies are impossible by separability, since diagonal conjugacy would give uncountably many orthogonal eigenvectors. A shear-fixed vector is diagonal-fixed as well. With $v(w)$ the upper shear, the products
\[
 u(n)v((d-1)/n)u(-n/d)\longrightarrow\mathrm{diag}(d^{-1},d)
 \qquad(d>0)
\]
fix the vector in the limit by strong continuity and unitarity. Time-map ergodicity then gives constancy. Since $M$ is an extreme invariant probability and is the average of the $u(1)$-invariant translates $u(t)_*\zeta$, these translates equal $M$ almost everywhere, so $\zeta=M$.
\end{proof}

\begin{lemma}[Information lost at a boundary]\label{info}
Under the witness law of Lemma~\ref{witness}, put $Y_j=Y(g_j)$ and
\[
             C_{m,k}=1000+20\log(m+1)+2\log(k+1).
\]
Then
\[
     \liminf_{b\to\infty} b^{-1}H(Y_0,\ldots,Y_{b-1})\ge H(P_k)-C_{m,k}.
\]
\end{lemma}
\begin{proof}
Write $D_j$ for bits $j\ell+1$ through $(j+1)\ell$. The chain rule and predictability of $z_j$ give
\[
 H(Y_0,\ldots,Y_{b-1})\ge b\ell-o(b)-\sum_{j=0}^{b-1}H(D_j\mid z_j,Y_j).
\]
The average conditional entropy on the right has upper limit at most $H(D_0^*\mid z,Y)$ in the limiting experiment with $z\sim M$, independent $t$ uniform, $g=u(t)z$, $Y=Y(g)$, $D_0^*$ the first $\ell$ bits of $t$. Indeed replace $z_j$ by a finite partition with null boundaries, forget the random index, and apply Lemma~\ref{witness} using continuity at generic points. Then take refining finite partitions generating the Borel sets and use conditional expectation convergence. Since $H(D_0^*\mid z)=\ell$, the loss relative to $H(P_k)$ is bounded by
\begin{equation}\label{loss}
                         I(Y;z)+H(Y\mid z,D_0^*).
\end{equation}
All subsequent arguments are in the limiting experiment.

Write $C_i(g)$ for the ordered bases \eqref{chart}. The matrix
$M_0=\sqrt m\, C_1(g)^{-1}C_2(g)$ is integral, by the definition of the cover. The two vertical rows up to a common scale are determined by $\alpha_1,\epsilon_1,M_0$. They give both future digit sequences. Two counts clipped at $k$ therefore suffice to specify $Y$ in addition. Thus
\[
 I(Y;z)\le I(\alpha_1;z)+1+H(M_0)+2\log(k+1).
\]
Write $C_1(g)=u(t)C_1(z)F$ for an integral unimodular matrix $F$ allowing either determinant sign. Given $z,F$, the horizontal row, hence $h,\beta$, is fixed. The sign follows from the determinant. As $t$ varies on the set yielding this $F$, the second vertical entry has slope $h$. By \eqref{chart} the inverse change of variables has
\[
        |dt/d\alpha_1|=1/(h^2(1+\alpha_1\beta)^2).
\]
The map is one-to-one on that set. Conditional on $z,F$ the density of $\alpha_1$ is at most $h^{-2}/\Pr(F\mid z)$, evaluated at that matrix. Compare with uniform measure on $(0,1)$ and average. Relative entropy to this fixed reference bounds the mutual information, giving
\[
              I(\alpha_1;z)\le H(F)+2\E\log(1/h).
\]

At the end of the window set $t'=\{2^\ell t\}$ and $z'=a_T u(2^{-\ell}\lfloor2^\ell t\rfloor)z$. Then $g'=a_Tg=u(t')z'$, and $z'$ is known from $z,D_0^*$ and has Haar law. Given the two matrices $F_i'$ with $C_i(g')=u(t')C_i(z')F_i'$, the final horizontal rows are known without $t'$. They determine the entire past in the time window, including all labels and counts. Therefore $H(Y\mid z,D_0^*)\le H(F'_1)+H(F'_2)$.

For explicit uniform constants, \eqref{tail} gives $\E\log(1/h)<4$. Each entry of $F,F'_1,F'_2,M_0$ is bounded in absolute value by $4\sqrt m/(h_a h_b)$ for the two corresponding chart heights, using \eqref{chart}, Cramer's rule and shear magnitude at most one. All heights have the Haar marginal. Comparing each integer entry with the distribution proportional to $(1+|n|)^{-2}$ bounds its entropy by $2+2\E\log(1+|n|)\le 24+\log m$. Summing these bounds in \eqref{loss} proves the lemma with room to spare.
\end{proof}

\section{Passage from clipped blocks to arbitrary permutations}

Take $b=\lfloor N/k\rfloor$. For a fixed $k$, the empirical block law and the empirical mean of $|L_1-k|+|L_2-k|$ converge to $P_k,k\eta_k$ outside sets meeting exponentially few binary prefixes, in the following precise sense. For each fixed tolerance, the fraction of $b\ell$-prefixes admitting any irrational extension violating the tolerance is at most $2^{-c b}$ for all sufficiently large $b$. Otherwise on a subsequence one signed violation of one statistic holds on $2^{b\ell-o(b)}$ such prefixes. Choose a witness for each. Lemma~\ref{witness} and continuity off a null set give the correct expected value at a random block, a contradiction.

We detail the deterministic comparison. The count lists cost at most $b k b_k+O(1)$ bits by indexing the two arrays. In either direction keep the common bits between each true $N$-string and the corresponding clipped $bk$-string using order-preserving partial maps. Apart from bounded initial discrepancies, if the total padding and truncation in one stream are $p_0,d_0$, the uncut stream length is $bk+d_0-p_0$. The number of retained bits is at least
\[
          bk-p_0-\max(0,d_0-p_0)-O_m(1)
             \ \ge\ bk-\sum_j|L_i(g_j)-k|-O_m(1).
\]
The common maps are determined by the two lists and bounded initial conventions, which may alternatively be specified in $O_m(\log N)$ bits. Transport every edge with both endpoints retained and complete arbitrarily to a bijection. In either direction the agreement count drops by at most
\begin{equation}\label{edit}
      \sum_{j=0}^{b-1}\sum_{i=1}^2 |L_i(g_j)-k|+2k+O_m(1).
\end{equation}
The absolute deviations accommodate the rounding of $T$, including any systematic length difference.

\subsection{Converse for lists}

Fix $k$ large enough that $0<a-\eta_k\le a+\eta_k<1$. Suppose lists of at most $2^{cN}$ permutations succeed at agreement $a$ on a set meeting $2^{b\ell-o(b)}$ distinct prefixes along a subsequence. Use a uniform sample of witnesses and choose a successful permutation for each witness. Its transported permutation $\Pi$ has entropy at most $cN+b k b_k+O_m(\log N)$. Its expected clipped score divided by $bk$ is at least $a-\eta_k-o(1)$ by Lemma~\ref{witness} and \eqref{edit}. Write $Y^b=(Y_0,\ldots,Y_{b-1})$. For fixed $s,g$ as in Lemma~\ref{tensor}, the Gibbs inequality conditional on $\Pi$ gives
\[
 H(Y^b\mid\Pi)\le \tfrac b2\max_S\log Z_S(g,s)
         -\sum_j \E g(Y_j)-s\E A_\Pi(Y^b).
\]
The averaged block marginal tends to $P_k$. Divide by $b$ and take the upper limit before infimizing over $s,g$. By \eqref{dual}, the resulting bound is $B_k(P_k,a-\eta_k)$. Lemma~\ref{info} and the chain rule imply
\[
              c\ge R_k(P_k,a-\eta_k)-b_k-C_{m,k}/k .
\]
Thus below this expression by any fixed slack the fraction of prefixes admitting success is exponentially small, uniformly over the lists.

\subsection{Achievability and effective exceptions}

Use Lemma~\ref{cover} for the clipped words with threshold slightly above $a+\eta_k$, then transfer via \eqref{edit}. More explicitly, choose a rational $a'$ in $(a+\eta_k,1)$. By Lemma~\ref{cover} and a subsequence contradiction, for each $\rho>0$ there is a fixed neighborhood of $P_k$ in which all sufficiently long types admit covers of size at most $2^{bk(R_k(P_k,a')+\rho)}$. There are polynomially many types for fixed $k$. Include all count lists and initial conventions. The resulting list covers all inputs with types in that neighborhood and mean count error within a sufficiently small fixed tolerance. Its exponent per digit is at most $R_k(P_k,a')+b_k+\rho+o(1)$. The excluded prefixes are exponentially few.

These bounds also apply to every individual input with binary prefix complexity $n-o(n)$. To see this, in the converse use the list of outputs of all programs of length at most $\lfloor cN\rfloor$ given $N$, with rational $c$ strictly below the bound and a rational agreement threshold. The successful $b\ell$-prefixes can be enumerated without repetitions by dovetailing programs and finite continued-fraction cylinders. Any successful irrational extension lies inside a rational interval of constant finite digit data, intersecting the interior of its binary prefix. Conversely a nonempty open intersection has an irrational extension. The same enumeration applies to atypical empirical statistics by specifying a rational one-sided test strictly between the expectation and the purported deviation. Exact time comparisons are as described above. A prefix in a set of size $2^{b\ell-\Omega(b)}$ then has a description given its length by its rank, with $O(\log N)$ overhead for $N$ and the rank length. This contradicts the hypothesis. On the upper side one need only describe the actual type, the count lists, initial conventions and the index in the first minimum cover found by finite search at the rational threshold. The type costs $O_k(\log N)$ bits. Arbitrary real thresholds follow by slack and continuity.

\subsection{Convergence and computability}

By the preceding arguments every lower and upper limiting description rate for these inputs is enclosed by
\begin{equation}\label{interval}
 \boxed{\quad R_k(P_k,a-\eta_k)-b_k-C_{m,k}/k
       \ \le\ R_m(a)\ \le\
       R_k(P_k,a+\eta_k)+b_k .\quad}
\end{equation}
Here the middle notation anticipates existence. On any compact subinterval of $(0,1)$ the functions $R_k(P_k,\cdot)$ are equi-Lipschitz by convexity, monotonicity and the bound one. For example their slopes up to $1-\delta$ are at most $1/\delta$. Thus the width tends to zero and
\[
                        R_m(a)=\lim_{k\to\infty}R_k(P_k,a).
\]
Inputs with the required complexity have full measure by counting short programs and Borel--Cantelli. The same enclosures with arbitrarily small extra slack give the two exponential list assertions since each binary prefix has measure $2^{-b\ell}$. Computability follows by searching for a sufficiently narrow certified interval using \eqref{program}, \eqref{dual} and the Haar integrations. One can dovetail over all $k$ for which the strict interior tests are certified. An effective speed in the ergodic theorem is unnecessary.

\subsection{General rational matrices}

Smith normal form writes $A=U\,\mathrm{diag}(m,1)V$ with $U,V$ integral unimodular projectively. The translations by integers, reflection and reciprocal generate the unimodular action. Each changes the continued fraction by a bounded number of initial digits, uniformly in the input, allowing a shift. For reflection use $1-[0;a,b,\ldots]=[0;1,a-1,b,\ldots]$ if $a>1$, and $[0;b+1,\ldots]$ if $a=1$. For the reciprocal reduce to positive arguments, where it inserts or removes the integer part in the digit string. Hence the two streams reduce to $y=\{Vx\}$ and $my$ up to bounded shifts. Transferring permutations by preserving common positions changes the score by $O_A(1)$ and multiplies list size by at most a constant depending on $A$. For $m=1$ the same argument gives the zero rate directly.

For each fixed irrational $x$, fractional-linear changes away from poles preserve the binary complexity hypothesis. Locally the inverse image of a sufficiently fine dyadic interval of length $2^{-n}$ lies in an interval of length $O_x(2^{-n})$ with rational endpoints obtained from the matrix and a fixed integer part. Specifying one of boundedly many binary prefixes costs $O_x(1)$ bits. Also the law of $\{Vx\}$ for uniform $x\in[0,1]$ has bounded density. For $V=\left(\begin{smallmatrix}a&b\\ c&d\end{smallmatrix}\right)$ it is the sum of inverse derivatives $|a-c(y+j)|^{-2}$ on the admissible branches. These are individually bounded by $(|c|+|d|)^2$ there and have summable tails for $c\ne0$. For $c=0$ the assertion is immediate. The exponential bounds transfer, allowing arbitrarily small fixed score slack and using continuity of the rate.

\section{A strict improvement over one-digit information}\label{comparison}

For a full-support law $\sigma$ on binary strings of length $d$ whose coordinate marginals are Bernoulli-$p$, let $J_\sigma(a)$ be the minimum mutual information over self-couplings with mean Hamming agreement at least $da$. Let $P=(1-p,p)$ with $p=\log(4/3)$ and let
\[
 P^{[2]}=\big(\log(5/4),\log(6/5),\log(6/5),\log(10/9)\big)
\]
in order $00,01,10,11$. These are the one- and two-digit indicator laws by integration of Gauss density. For $a>a_0$ the binary self-coupling with minimal information at the given threshold has off-diagonal entries $(1-a)/2$ and diagonals fixed by the marginals, by convexity and the independent optimum at $a_0$.

\begin{prop}\label{strict}
For every $a_0<a<1$,
\[
                 R_m(a)\le \tfrac12 J_{P^{[2]}}(a)<J_P(a).
\]
For $a\le a_0$ the rate is zero.
\end{prop}
\begin{proof}
For Lebesgue-typical $x$ both $x$ and $Ax$ have the limiting disjoint $d$-word law $\sigma$ of the Gauss process for $d=1,2$. This uses ergodicity of powers of the Gauss map, which also follows from the uniform lower bound on conditional probability of future events given exact prefixes, as in \eqref{qbnote} below. For fixed strings with types close to $\sigma$, take an optimal coupling at a slightly higher agreement. Approximate it by integer pair counts with the actual two marginals. One may round down every cell and then add missing counts after first changing the target marginals by maximal couplings. The change in normalized counts tends to zero. A uniform random permutation of the $n$ length-$d$ blocks realizes this joint table with probability
\[
         \frac{\prod_i n_{i\cdot}!\prod_j n_{\cdot j}!}
              {n!\prod_{ij}n_{ij}!}
        =2^{-n(I+o(1))}.
\]
A list of size $2^{n(I+o(1))}$ covers all string pairs with these two types by a union bound, using an extra factor linear in $n$. An exhaustive search from the types and table, encoded with $O_d(\log n)$ bits, makes the list available to a decoder. Extend over any leftover symbols. By existence of the individual rate, continuity and vanishing slack, $R_m(a)\le J_\sigma(a)/d$. In particular the independent coupling gives the zero region.

Here is the strict inequality in general when $\sigma\ne P^{\otimes d}$. For $s\ge0$ write $A$ for the number of agreeing coordinates of two strings in this paragraph and put
\[
 \Phi_\sigma(s)=\max_{Q_1=Q_2=\sigma}\{s\E_Q A-I_Q\}
 =\min_{r>0}\left\{\log\sum_{x,y}\sigma(x)\sigma(y)r(x)r(y)2^{sA(x,y)}
                    -2\E_\sigma\log r\right\}.
\]
In this display $Q$ is a joint law with the indicated marginals. The identity follows by Gibbs' formula and the marginal constraints. A maximizer has full support, since mixing a zero entry with the independent law gains entropy of order $-\delta\log\delta$ at linear cost. Lagrange multipliers and symmetry then give the positive minimizing scales, up to common normalization. Choose the one-digit scale $r_0$ so $K_{ij}=r_0(i)r_0(j)2^{s\one_{\{i=j\}}}$ satisfies $KP=\mathbf1$ with $P$ a column vector. For $s>0$ the matrix $K$ is positive definite. The tensor power $K^{\otimes d}$ is positive definite and maps $P^{\otimes d}$ to $\mathbf1$. Thus
\[
 w^{\mathsf T}K^{\otimes d}w\ge(\mathbf1^{\mathsf T}w)^2,
\]
with equality only for $w$ proportional to $P^{\otimes d}$ by Cauchy--Schwarz in this inner product. Write $r=r_0^{\otimes d}f$ in the minimizing expression and apply this inequality to $w=\sigma f$ pointwise. Jensen's inequality gives
\[
 \Phi_\sigma(s)\ge d\Phi_P(s)+2\big(\log \E_\sigma f-\E_\sigma\log f\big)
              \ge d\Phi_P(s).
\]
Equality would require $f$ constant and $\sigma=P^{\otimes d}$. Hence the pressure inequality is strict. Finally $J_\sigma(a)=\max_{s\ge0}(sda-\Phi_\sigma(s))$ by convex duality. The maximizing $s$ is finite since the diagonal coupling attains agreement one, and positive since independence is infeasible at $a>a_0$. Evaluating at this $s$ proves strictness. The entries of $P^{[2]}$ are not the product law, since $\log(10/9)\ne p^2$.
\end{proof}

For completeness, the Gauss conditional density given the backward tail $t$ is $(1+t)/(1+ut)^2$ in future coordinate $u$, by the invariant density in \eqref{chart} at returns. Thus for any length-$r$ cylinder $B$ and measurable $E$,
\begin{equation}\label{qbnote}
    \Pr(G^{-r}E\mid B)\ge c\,\gamma(E)
\end{equation}
with an absolute $c>0$, where here $G$ denotes the Gauss map. For a set invariant under its $d$th power apply this at multiples of $d$ to the set and its complement. Martingale convergence on prefixes forces measure zero or one.

\subsection{An explicit upper bound at sixty percent agreement}

In the order $00,01,10,11$, use the symmetric coupling with marginals $P^{[2]}$ and strictly upper triangular entries in row order
\[
  10^{-9}(78488142,78488142,33481807,46857750,41172299,41172299).
\]
The diagonals are the marginal masses minus the respective off-diagonal row sums and are all positive. Its agreement is $0.600000004$. Its information per position, compared with the one-digit optimum at $0.6$, gives
\[
 R_m(0.6) \ \le\ I_{\rm pair}/2
      < 0.02223304916 < 0.02238334694 < J_P(0.6).
\]
To reproduce the inequalities, rescale each logarithm argument by powers of two to $1\le x\le2$. With $z=(x-1)/(x+1)$, approximate $\ln x$ by $2\sum_{j=0}^{41}z^{2j+1}/(2j+1)$ with remainder between zero and $2z^{85}/(85(1-z^2))$. The accompanying script uses outward rational rounding throughout. This is a feasible upper bound. The optimization in \eqref{interval} is required for converging two-sided bounds.

\section{Positive cost above chance}\label{positive}

We include the needed two-coordinate version of the argument of \cite{short} to specify the dependence on fixed permutations and to make positivity checkable here. Take $m\ge2$. It suffices to show that for every $\delta>0$ the probability for uniform $x\in[0,1]$ that a \emph{single prescribed} permutation gives agreement greater than $a_0+\delta$ is $O_\delta(e^{-c_\delta N})$ with constants independent of that permutation. The union bound and list achievability then imply $R_m(a)>0$ for $a>a_0$.

\subsection{Two crossing counts}

For a lattice let $C_t$ count records with horizontal coordinate in $(1,e^{t/2}]$ for $t\ge0$, with $C_{-t}(g)=-C_t(a_{-t}g)$. These counts are additive along the flow. Their absolute values on bounded times are uniformly bounded, including with the tied horizontal convention. Indeed three records in $(r,2r]$ would include two with the same weak vertical sign, whose difference after ordering would contradict the earlier strict record. Use $C_{i,t}$ for the two coordinates on $X$.

\begin{lemma}\label{phase}
Suppose $|F|=1$ is measurable and for each fixed $t$, almost everywhere,
\[
 F(a_t g)/F(g)=\zeta_1^{C_{1,t}(g)}\zeta_2^{C_{2,t}(g)},\qquad |\zeta_i|=1.
\]
Then both $\zeta_i$ are roots of unity.
\end{lemma}
\begin{proof}
Work locally where the two ordered bases have fixed integral labels relative to a local lift and both current chart thresholds are strict. We need only charts around the regular periodic points used below. On a smaller neighborhood a sufficiently small fixed lower shear preserves both horizontal rows, hence both backward count histories almost everywhere. The transfer identity at $-n$ shows that the ratio of $F$ at the sheared and unsheared points is the corresponding ratio at their backward endpoints. This tends to one in probability. Indeed the endpoints differ by a shear tending to the identity, and both endpoint distributions, from normalized Haar on the neighborhood, have bounded densities relative to $M$. Use Lusin's theorem on a compact set of arbitrarily large measure.

For a small upper shear use forward time. The vertical rows are unchanged, so both forward strings of basis updates are unchanged. At time $n$ the endpoint shear tends to the identity. With probability tending to one the same terminal basis labels apply, since almost every endpoint is interior to an open reduction chart and its law has bounded density. More explicitly, on a compact set of arbitrarily large Haar measure there is a uniform neighborhood of identity preserving the active labels relative to the endpoint lift. Equality of the terminal labels and the common update strings imply equality of the two cumulative counts, since distinct steps use distinct basis pairs. Lusin's argument now yields local almost-everywhere invariance under the upper shear as well.

This implies local almost-everywhere constancy. To check the quantifiers, fix small $s\ne0$. The product map
$(r,t,w)\mapsto v(r)u(t)v(w)u(-s)$ for the upper shear $v$ and lower shear $u$ has rank three at $(0,s,0)$ by differentiation. All partial products stay in the chart on a smaller open set for nearby parameters. For each fixed group element sufficiently near identity we therefore have equality almost everywhere with the translate there. Fubini in the coordinates $(g,H)\mapsto(g,Hg)$ gives equality for almost every pair on a still smaller neighborhood.

Let $\phi=(1+\sqrt5)/2$. In \eqref{chart} take the first lattice given by $C_*$ at $\alpha=\beta=1/\phi$, $\epsilon=h=1$. With $B=\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$ choose $n>0$ such that $B^{2n}\equiv I\bmod m$. Then
$a_{4n\ln\phi} C_*=C_* B^{-2n}$ by the two row eigenvectors. This gives a common period of $(C_*\Gamma,C_*D\Gamma)$ because $D^{-1}B^{-2n}D$ is integral unimodular. Shift both times slightly to put the two bases strictly inside their charts. Both lattices have irrational row directions.

The first factor has all digits one and $2n$ crossings per period. The second has a digit greater than one. In fact its vertical row is proportional to $(-m,1/\phi)$, so its vertical ratio is a unimodular fractional-linear image of $-m\phi$. The primitive quadratic form of this number has discriminant $5m^2$, preserved by unimodular substitution. A periodic all-one ratio would be $1/\phi$ of discriminant $5$. At each digit $d$ the horizontal pair before rescaling obeys
\[
  \phi q_{\rm next}+q=\phi(\phi q+q_-)+\phi(d-1)q .
\]
Over the common period the horizontal pair in the original lattice scales by $\phi^{2n}$. Thus the second count is strictly smaller than $2n$. Let the counts be $l_1>l_2$. They are locally constant for this time interval near the shifted point by strict finite itinerary conditions. A small positive-measure neighborhood and its image both lie in the same neighborhood of almost-everywhere constancy. Applying the transfer identity gives $\zeta_1^{l_1}\zeta_2^{l_2}=1$. Reversing the pair, which is possible on $X$, gives $\zeta_1^{l_2}\zeta_2^{l_1}=1$. This proves the lemma without evaluating the measurable function at any prescribed point.
\end{proof}

We may shift the second time origin by any fixed amount $w$, since the change in its count is the coboundary $C_{2,w}(a_t g)-C_{2,w}(g)$ and can be absorbed in $F$. For either $r=m$ or $r=1/m$ put $D_r=\mathrm{diag}(\sqrt r,1/\sqrt r)$. Use pairs
$(g\Gamma,D_r^{-1}gD_r\Gamma)$, i.e. shift the second time origin of the normalized pair. For $r=1/m$ the unshifted space is the same since $D^{-1}=WDW^{-1}$ and $W\in\Gamma$. Thus Lemma~\ref{phase} still applies.

Let $(\Sigma,\nu,R)$ be the return system to first-factor crossings with the finite sheets retained. It has the probability described after \eqref{chart}, is ergodic by suspending invariant sets, and has roof $\tau$. Write $d(z)=C_{2,\tau(z)}(z)$ and $S_j=\sum_{i=0}^{j-1}d\circ R^i$. We claim
\begin{equation}\label{anti}
                  \frac1J\sum_{j=1}^J\sup_l\nu(S_j=l)\longrightarrow0 .
\end{equation}
The unitary $U_\theta f=e^{i\theta d}f\circ R$ has no eigenvectors for almost every $\theta$. Indeed, if an eigenvector exists, take one of eigenvalue $\omega$, normalize it to modulus one by ergodicity and put $F(a_s z)=f(z)e^{-i\theta C_{2,s}(z)}$ for $0\le s<\tau(z)$. The return identity gives Lemma~\ref{phase} with phases $\omega,e^{-i\theta}$, forcing the latter to be a root of unity. The half-open count convention also handles simultaneous returns. For almost every $\theta$ the spectral measure of the constant vector is therefore atomless. Integrating geometric averages against two copies of that measure gives $J^{-1}\sum_{j\le J}|\langle U_\theta^j1,1\rangle|^2\to0$. Integrate in $\theta$ and apply Parseval to get a vanishing Ces\`aro mean of $\sum_l\nu(S_j=l)^2$. This gives \eqref{anti}.

\subsection{Transfer uniform in the starting prefix}

For uniform $y$ in a whole unit interval with integer endpoints let $\mathcal F_l$ record its first $l$ digits and integer part. Write $N_y(Q)=\max\{i:q_i(y)\le Q\}$ with $q_0=1$, and $B_l(y)=N_{ry}(q_l(y))$. For $l\ge2$ its oscillation on each length-$l$ cylinder is bounded by a constant $E_r$. Indeed, if $Q=q_l$, the image cylinder has length at most $r/Q^2$. The count up to $Q$ changes only at rationals of denominator at most $2Q$, spaced at least $1/(4Q^2)$ apart, by the cylinder endpoint formula. At a single rational the two limiting counts differ by at most one. The two finite expansions differ by replacing a final digit $a\ge2$ with $a-1,1$ and are followed on their respective sides by a digit tending to infinity. At integers the first digit on one side tends to infinity and on the other side is one followed by a digit tending to infinity. This proves the bound.

We need a stability fact. Among the members without horizontal vectors of a fixed compact set of lattices, the change of $C_t$, $t\ge0$, under upper triangular left multipliers of positive diagonal in a compact family is uniformly bounded. Bounded diagonal motion costs a bounded number at both endpoints. For an upper shear of size at most $W_0$ choose $\eta>0$ so $2\eta\sqrt{1+W_0^2}$ is smaller than the uniform shortest length. Among vectors with $|p|\le\eta$, the signs and horizontal ordering cannot change during shear, as a vertical vector or difference at an intermediate shear would contradict the bound. Hence record status among these vectors is preserved, since competitors need no larger vertical magnitude. All records of sufficiently large horizontal coordinate lie in this strip uniformly before and after the shear. Indeed Minkowski's theorem in $|p|\le\eta$, $|q|\le R$ supplies a competitor for fixed large $R$, with nonzero horizontal coordinate by the same shortest-length bound. The strip vectors move horizontally by at most $W_0\eta$. The uniform count bound on intervals of bounded multiplicative length handles the endpoint and the initial bounded range.

Let $b_l$ be the minimum of $B_l$ over irrational extensions of the observed prefix. For any prescribed integer targets $t_l$ and fixed $A_0$, 
\begin{equation}\label{uniform}
 \sup_{l\ge2,\ \mathcal F_l\text{ cylinders }I,\ (t_i)}
 \frac1J\sum_{j=1}^J\Pr\big(|b_{l+j}-t_{l+j}|\le A_0\mid I\big)\longrightarrow0 .
\end{equation}
To verify this, at the $l$th crossing the normalized lattice $a_{2\ln Q}u(y)\Gamma$ has basis \eqref{chart} with $h=1$, $\beta=q_{l-1}/Q$, $\alpha=G^l\{y\}$ for the Gauss map $G$. Its sign and integral lift labels are fixed by the prefix, so the sheet is fixed. The second lattice is $a_{2\ln Q}u(ry)\Gamma$. Replace $\beta$ by an independent uniform $\beta'$ on the same sheet keeping $\alpha$. The resulting section law is bounded by a constant times $\nu$ since the conditional density of $\alpha$ is $(1+\beta)/(1+\beta\alpha)^2$. Both first bases range in a compact family and the finite covering gives compactness of the second lattices. The vertical rows of the two first bases are proportional with bounded positive ratio and reciprocal. The left transition, and its conjugate by $D_r$ for the second lattice, are bounded upper triangular motions of the kind just treated. There is no horizontal vector since $\alpha$ is irrational and the sheet changes are projectively rational.

The times to the $j$th next first crossing differ by at most $2\ln2$ because the horizontal growth factors are $P+\beta Q'$ and $P+\beta'Q'$ for the same continuants $P\ge Q'\ge0$. The second count over this interval before replacement is exactly $B_{l+j}-B_l$, by the convergent description. Stability and the time bound give a bounded difference from $S_j$ at the randomized section point. The oscillation estimates for $B_l$ and $B_{l+j}$ now give \eqref{uniform} by \eqref{anti}, since enlargement by a bounded integer radius costs a constant factor.

Fix $\delta>0$. Choose $J$ large enough that each block of $J$ consecutive events in \eqref{uniform} has conditional expected sum at most $\delta J/2$ given the prefix just before the block. The indicators are adapted. Subtract these conditional expectations from the block sums and apply Azuma's inequality with increments bounded by $J$. Discarding bounded endpoints gives
\begin{equation}\label{few}
       \Pr\big(\#\{2\le l\le N: |b_l-t_l|\le A_0\}>\delta N\big)
           \le C_\delta e^{-c_\delta N}.
\end{equation}
Constants may also depend on $A_0,m$. For the reverse comparison $y=mx$ one averages the estimates on the $m$ whole unit intervals.

\subsection{Center the last unrevealed digit}

Set $f_i(y)=U_i(y)-p$. Conditional on $\mathcal F_l$ the future density from the preceding proof lies in a compact family in $L^1(\gamma)$. Mixing of the Gauss map gives
\[
 \sup_{l\ge2}\|\E(f_{l+H}(y)\mid\mathcal F_l)\|_\infty\to0
                  \qquad(H\to\infty).
\]
For details, \eqref{qbnote} applied to tail events and their complements implies tail triviality by martingale convergence. Reverse martingale convergence then gives mixing, uniformly for the compact family of initial densities by finite approximation.

For a prescribed paired row $(i,j)$, $j=\pi(i)$, consider the two orientations $(y,ry)=(x,mx),(mx,x)$ and the corresponding order of the indices. Discard $O(H)$ rows so both indices exceed $H+2$. In the first orientation use $l=i-H$, and select the row if $b_l>j+A_0$. This is prefix measurable. For a sufficiently large $A_0$, the digit $U_j(ry)$ is then fixed on this entire prefix cylinder. Indeed every extension has $q_{j+2}(ry)\le Q/R_0$ by Fibonacci growth with arbitrarily large fixed $R_0$ as $A_0$ increases. Its distance from the endpoints of its $j$-cylinder is at least $1/(4q_{j+2}(ry)^2)$ by the deeper cylinder bound. The whole image has diameter at most $r/Q^2$. Take $R_0^2>4r$. The reversed orientation uses the identical rule with indices exchanged.

Selection requires the strictly larger of $q_{i-H}(x)$ and $q_{j-H}(mx)$. Conversely for the orientation of a maximal such denominator we have $B_l\ge j-H$ in its own notation. Therefore $b_l\ge j-H-E_r$. Choosing $A_0>H+\max_r E_r$ as well, failure of selection in both orientations implies a near coincidence counted by \eqref{few} with target $t_l=j$. In each orientation these are prescribed targets since the matching is a permutation. Outside exponentially small exceptions at most $2\delta N+O(H)$ rows are unselected.

In either orientation the selected sum of products is a sum of $P_l f_{l+H}(y)$ where $P_l$ is prefix measurable, bounded by one, and zero when unselected. Subtract each conditional mean of $f_{l+H}$, at cost at most an arbitrarily small multiple of $N$ by fixing $H$ large. On each residue modulo $H$ the resulting terms are bounded martingale differences. Azuma and a union bound give exponential tails for a fixed positive deviation of the normalized sum. The two marginal sums follow by the same argument with coefficient one. Finally agreement minus $a_0$ in a row is $(2p-1)(f_i(x)+f_j(mx))+2f_i(x)f_j(mx)$. Taking $\delta$ and the mean errors small proves the prescribed-permutation estimate and strict positivity. This finishes Theorem~\ref{main}.

\section{A joint characterization}

The companion manuscript \cite{rigidity} studies $D$, the context dimension of Nandakumar, Pulari and Akhil S defined by taking the infimum over all finite truncations and context lengths. Combining its Theorem~1 with Theorem~\ref{main} gives the following statement for a rational projective transformation $A$. For any fixed $p^2+(1-p)^2<a<1$, the following are equivalent.
\begin{enumerate}
\item $D(Ax)=D(x)$ for every irrational $x$.
\item On some input whose binary prefixes have complexity $n-o(n)$, there are permutations of description cost $o(N)$ attaining agreement at least $a$ for all sufficiently large $N$.
\item The primitive integral matrix of $A$ has determinant $\pm1$.
\end{enumerate}
Indeed, the second property is equivalent to vanishing of the rate. In that case it holds for every such input. The first property is the separate rigidity theorem. The equivalence does not require the exceptional sets in the two arguments to coincide.

\end{document}